\documentclass[aps,prl,10pt,floatfix,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{lmodern}\usepackage{graphicx,booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hypertexnames=false]{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={Absence of Ballistic Current, Canonical Zero-Temperature Conductivity, and Local Current Probes in the Three-Dimensional Anderson Model},
  pdfauthor={Jiaxu Wen}
}

\usepackage{adjustbox}
\newcommand{\mathscr}[1]{\mathcal{#1}}

\newcommand{\fitmath}[2]{\adjustbox{max width=\dimexpr\linewidth-#1pt\relax}{$\displaystyle #2$}}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{Absence of Ballistic Current, Canonical Zero-Temperature Conductivity,\texorpdfstring{\\}{ }and Local Current Probes in the Three-Dimensional Anderson Model}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{2 January 2027; version 1.6.0}

\begin{abstract}
Can a persistent current survive arbitrarily weak randomness? For the cubic Anderson model with independent site potentials uniform on $[-\lambda,\lambda]$, we show that the velocity has zero projection onto the kernel of the Liouvillian for every $\lambda>0$, answering the question of Klein and M\"uller for this law. The disorder-averaged mean-square displacement is therefore $o(t^2)$. A sharper estimate at each prescribed Fermi energy rules out a zero-frequency atom even in the limit of cooling. The conductivity measures converge in total variation, uniformly in the Fermi energy and on compact intervals of positive disorder. Their limiting total mass is strictly positive inside the spectrum. In the weak-disorder conducting interval, both of Nakano's constant-field prescriptions recover the positive dc coefficient after conversion to the charge-current sign, despite the logarithmic divergence of the squared static Fermi-projection norm. Finite bond-current probes with nonzero circulation detect the closed absolutely continuous support. On the positive-density branch, the limiting momentum-space current measure has a density of rank two at almost every wave vector. The two transverse channels detected in this way are distinct from the spatially uniform dc response.
\end{abstract}

\maketitle
\setcounter{secnumdepth}{2}

\section{Introduction, Model, and Main Results}

Consider the three-dimensional Anderson Hamiltonian on $\ell^2(\mathbb{Z}^3)$,
\[
\begin{gathered}
(H_\lambda f)(x) = -\sum_{|y-x|_1 = 1} f(y) + \lambda \omega_x f(x),\\
\omega_x \stackrel{\mathrm{iid}}{\sim} \mathrm{Unif}[-1,1],
\end{gathered}
\]
at an \textbf{arbitrary} fixed positive disorder strength $\lambda > 0$. Its almost-sure spectrum is $\Sigma_\lambda = [-6-\lambda, 6+\lambda]$. Let $X = X_j$ denote a coordinate position operator, $v = i[H_\lambda, X_j]$ the associated velocity operator, $\tau(F) = \mathbb{E}\langle\delta_0, F\delta_0\rangle$ the trace per unit volume, and $\Phi_\lambda(da,db)$ the joint spectral measure of left and right multiplication by $H_\lambda$ at $v$ in the covariant Hilbert space $\mathcal{K}_2$, normalized by $\int f(a)g(b)\,d\Phi_\lambda(a,b) = \tau(f(H_\lambda) v g(H_\lambda) v)$.

Klein and M\"uller~\cite[Remark 6]{KM08} ask whether the velocity has a component in the kernel of the Liouvillian at nonzero disorder. Such a component would survive infinite time averaging. At large disorder complete localization implies that this component vanishes. We show for the box law that it vanishes at every positive disorder, including regimes with absolutely continuous spectrum. A more local question is whether concentration at a single Fermi level can create a zero-frequency atom on cooling. The weak-star statement for almost every level in Ref.~\cite[Eq.~(1.33)]{KM14} does not decide this. We obtain convergence in total variation at every level, uniformly over levels and compact intervals of positive disorder.

Both results follow from one estimate: the joint current mass in a square of radius $r$ centered at $(E,E)$ is $o(r)$ for every prescribed $E$. The proof compares the two resolvent signs after replacing a single potential. Its last step keeps the random limiting kernel distinct from the underlying disorder, even at an energy without an ordinary boundary value.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{assets/current_figure.pdf}
\caption{The on-shell estimate concerns the joint current measure in a shrinking square around $(E,E)$ in the two-energy plane. The dashed line is the zero-frequency diagonal. The diagram is schematic; it shows no measured density.}
\label{fig:on-shell}
\end{figure}

A finite loop probes a different part of the current correlations. We find that the energy support detected by a probe with nonzero circulation is exactly the closed absolutely continuous support. The limit has two transverse polarizations almost everywhere in momentum. Neither the support nor this rank constrains the density at the single wave vector $k=0$ as required for a positive homogeneous dc limit. The weak-disorder result of Ref.~\cite{WenOverview} uses additional input there.

\paragraph{Notation and supporting estimates.}
SI consists of the energies having a neighborhood of strong dynamical localization: for each compact subinterval $I$ there and each $p>0$, the expected supremum over time of the $p$th spatial moment of $e^{-itH}1_I(H)\delta_x$ is finite for every site $x$. MT is its relative complement in the spectrum. Write $\mathcal L F=HF-FH$ in the trace Hilbert space, and let $Q_0$ denote its spectral projection at zero. The inner product is $\tau(F^*G)$. Supplement Part I gives an alternative proof of the current-projection identity, and Part II contains the conditional response estimates DC1--DC7. Its linked supporting-proof index locates SP1 (dynamical criteria D1--D11), SP2 (spreading estimates Sp), and the other auxiliary estimates. In Sp1, $\mathcal B_\lambda$ consists of energies at which $G_\eta(0,0)$ has an almost surely finite limit with positive imaginary part with positive probability. Sp2 upgrades this to simultaneous entrywise convergence and strictly positive imaginary diagonal almost surely. The closed a.c. support is its essential closure (Sp2).
\section{On-Shell Current Vanishing at Every Prescribed Energy}\label{sec:p1-os}

\subsection{Os1. Statement}

Use Sec.~I on \(\mathbb Z^3\) with hopping one, \(H=-\mathcal A+V\), and \(V_x\) independent uniform variables on \([-\lambda,\lambda]\). Fix a coordinate \(j\). Write \(v=i[H,X_j]\), \(\tau(C)=\mathbb E C_{00}\), and let \(\Phi=\Phi_\lambda\) be the joint spectral measure of left and right multiplication by \(H\) at \(v\) in the trace Hilbert space of the introduction. In particular
\[
\int f(a)g(b)\,d\Phi=\tau(f(H)v g(H)v).
\]
The measure is symmetric. The current \(v\) is a bounded self-adjoint, purely imaginary, skew-transpose matrix supported on nearest-neighbor bonds. In particular it is unchanged by a change in the potential. Set
\[
\begin{gathered}
G_\eta=(H-E-i\eta)^{-1},\qquad A_\eta=\Im G_\eta,\\
B(E,\eta)=\tau(A_\eta v A_\eta v),\qquad I_r(E)=[E-r,E+r].
\end{gathered}
\]
All resolvents here are in infinite volume. For \textbf{every} fixed \(\lambda>0\) and real \(E\),
\begin{equation}
\lim_{\eta\downarrow0}\eta B(E,\eta)=0,\qquad
 \lim_{r\downarrow0}r^{-1}\Phi_\lambda(I_r(E)^2)=0.
\tag{Os1}
\end{equation}
The conclusion does not bound \(B(E,\eta)\) by a constant or determine whether it has a positive finite limit. No preparation of a weak-disorder network, spectral type or mobility edge assumption enters this argument.

\subsection{Os2. Bounds surviving a zero-height limit}

Put \(M=1/(2\lambda)\). Single-site averaging gives \(\mathbb E(A_\eta)_{xx}\le\pi M\) and a mean spectral density bounded by \(M\). Indeed after conditioning off \(x\), the diagonal inverse is \((V_x-z)^{-1}\) for \(\Im z>0\). Integrate its imaginary part and then use Poisson inversion. In particular the marginals of \(\Phi\) are bounded by \(M\|v\|^2\) times Lebesgue measure.

For distinct sites \(x,y\), let \(A_\eta[x,y]\) denote the two-by-two principal block. We need
\begin{equation}
\mathbb E\det A_\eta[x,y]\le\pi^2 M^2 .
\tag{Os2}
\end{equation}
This is the Minami determinant estimate, cf.~\cite[Lemma 1]{BHS07} for finite cubes. Here is the two-site averaging proof in the present setting. Conditional on the other sites, the corresponding block of \(G_\eta\) is
\[
\begin{gathered}
C=(\operatorname{diag}(s,t)-Z)^{-1},\\
Z=\begin{pmatrix}a&b\\ b&d\end{pmatrix},\quad
 Y=\Im Z>0,\quad s=V_x,\quad t=V_y.
\end{gathered}
\]
This is the Schur complement of the complementary resolvent. The symmetry uses reality of the hopping, and \(Y\ge\eta I\). We have \(\Im C=C^*YC\). With \(z_s=d+b^2/(s-a)\) and \(q=(b/(s-a),1)^{\mathsf T}\),
\[
\det\Im C=\frac{\det Y}{|s-a|^2|t-z_s|^2},\qquad
 \Im z_s=q^*Yq\ge\frac{\det Y}{\Im a}.
\]
The equality follows from \((Z-\operatorname{diag}(s,0))q=(0,z_s)^{\mathsf T}\) and the inequality by minimizing in the first coordinate. Integrating first over real \(t\) gives at most \(\pi\Im a/|s-a|^2\), then integration over \(s\) gives \(\pi^2\). The density bound proves (Os2).

We also need tightness of individual complex entries of \(G_\eta\). For a diagonal use the same conditional formula as in single-site averaging. For a two-site block, put \(r=(s+t)/2,\ h=(s-t)/2\) and fix \(h\). Unitarily triangularize \(Z-\operatorname{diag}(h,-h)\) with diagonal entries \(z_1,z_2\) and upper entry \(b_1\). Positivity of the imaginary part gives \(|b_1|\le 2\sqrt{\Im z_1\Im z_2}\). Inverting the triangular matrix subtracted from \(rI\) shows
\[
\|C\|\le 4\max_{i=1,2}|r-z_i|^{-1}.
\]
Indeed the off-diagonal entry is bounded by \(2/\sqrt{|r-z_1||r-z_2|}\). At fixed \(h\) the exceptional \(r\)-length for \(\|C\|>R\) is at most \(16/R\). The range of \(h\) is bounded, the Jacobian is two and the joint density is bounded. This proves a uniform \(O_\lambda(1/R)\) tail.

Define the stationary matrix
\[
J_\eta=\eta A_\eta v A_\eta .
\]
It is purely imaginary, Hermitian and skew-transpose because \(A_\eta\) is real symmetric. Its diagonal is zero. For finite rows \(b,d\) one has
\begin{equation}
|b J_\eta d^*|\le \|v\|\sqrt{b A_\eta b^*}\sqrt{d A_\eta d^*}.
\tag{Os3}
\end{equation}
This follows by inserting \(\eta A_\eta^{1/2}vA_\eta^{1/2}\), of norm at most \(\|v\|\). For individual entries one gains the stronger bound
\begin{equation}
|(J_\eta)_{xy}|\le\|v\|\sqrt{\det A_\eta[x,y]}\quad (x\ne y).
\tag{Os4}
\end{equation}
In the bilinear pairing of the real vectors \(A_\eta^{1/2}\delta_x,A_\eta^{1/2}\delta_y\) through the inserted skew-transpose matrix, subtract the projection of the second vector onto the first. The product of the resulting lengths is the square root of the Gram determinant. If the first vector is zero, the entry is zero. Equations (Os2) and (Os4) give uniform integrability of every entry of \(J_\eta\). A diagonal first-moment bound for \(A_\eta\) by itself would not justify this passage to the limit.

\subsection{Os3. Joint law at a fixed energy}

Fix \(E,\lambda\) and any sequence of positive heights tending to zero. Resample \(V_0\) independently to obtain \(H'=H+cP_0\), where \(c=V'_0-V_0\) and \(P_0=|\delta_0\rangle\langle\delta_0|\). In particular \(c\ne0\) almost surely. Primes on resolvents and imaginary parts refer to this operator. Take a subsequential weak limit of the joint laws of the underlying pair of potentials, all entries of \(G_\eta,G'_\eta\), and all entries of \(J_\eta\). These variables take values in a countable product of finite-dimensional spaces. The preceding tightness estimates give joint tightness by choosing coordinate compact sets with summable error probabilities. Write \(\eta_n\) for the subsequence, \(\mathbf E\) for expectation in the limiting law and
\[
G,\ G',\ A=\Im G,\ A'=\Im G',\ J
\]
for its matrix coordinates. They are kernels on finite vectors. We make no assumption that \(G\) or \(G'\) is a boundary value measurable in the underlying potential. The base pair still has its original law. Both \((H,A,J)\) and \((H',A')\) separately have stationary laws. The full coupling with a distinguished resampled site need not be stationary.

The following properties hold almost surely. Positivity of \(A,A'\), the symmetries of \(J\), and (Os3) for \(A,J\) pass to the limit on finite sets by closedness. It suffices to use rational real and imaginary parts and then continuity. Also \(\mathbf E A_{xx},\mathbf E A'_{xx}\le\pi M\) by truncation. Uniform integrability and the finite range of \(v\) imply
\begin{equation}
\lim_n\eta_n B(E,\eta_n)=\mathbf E (v J)_{00}.
\tag{Os5}
\end{equation}
Both \((H-E)J=0\) and \(J(H-E)=0\) hold entrywise. Indeed \(\|(H-E)A_\eta^{1/2}\|\le\sqrt\eta\), so by the factorization in (Os3) the absolute value of the \(xy\) entry of \((H-E)J_\eta\) is at most \(\sqrt\eta\|v\|\sqrt{(A_\eta)_{yy}}\). It goes to zero in mean. Left multiplication by \(H-E\) is a finite sum in each entry and the other equality follows by adjunction.

Let \(U=I-cG'P_0\). The rank-one identities
\begin{equation}
A'=U A U^*,\qquad
 (1-cG'_{00})(1+cG_{00})=1
\tag{Os6}
\end{equation}
hold entrywise. At positive height use \(G'_\eta=(I-cG'_\eta P_0)G_\eta\) and \(A_\eta=\eta G_\eta G_\eta^*\). Every entry on the right of (Os6) involves only finitely many coordinates, so the identities persist. In particular \(A'_{00}=|1-cG'_{00}|^2 A_{00}\) and the factor is nonzero.

Use the single column \(\psi=J\delta_0\). Since \(\psi_0=0\), \(U\psi=\psi\). For every finite row \(b\),
\begin{equation}
\begin{gathered}
|b\psi|\le\|v\|\sqrt{A_{00}}\sqrt{b A b^*},\\
|b\psi|\le\|v\|\sqrt{A_{00}}\sqrt{b A'b^*}.
\end{gathered}
\tag{Os7}
\end{equation}
The second inequality applies the first one to \(bU\), a finite row. This simultaneous control is what permits two different Hamiltonians to act on the same column. All kernels in these uses have adequate growth for exponentially decaying rows. For example \(\mathbf E|J_{xy}|\le \|v\|\pi M\) by (Os3), and \(\mathbf E|A_{xy}|\le\pi M\) by positivity. Summation with a sufficiently high inverse power of \(1+|x|+|y|\) implies almost sure polynomial growth. The same argument applies to \(A'\).

\subsection{Os4. Two resolvent averages acting on the column}

For \(\epsilon>0\) and the two signs define, using the \textbf{actual base sample} in the limiting probability space,
\[
S_\epsilon^\pm=\epsilon(\epsilon I\pm i(H-E))^{-1},\qquad
 D_\epsilon^\pm=S_\epsilon^\pm v .
\]
Use analogous primed operators. At fixed \(\epsilon\) their kernels decay exponentially with deterministic constants. To see this conjugate \(H\) by the exponential of a truncated distance function of slope \(a>0\). The nearest-neighbor perturbation has norm at most \(6(e^a-1)\). Take this below \(\epsilon/2\), use the inverse identity, and remove the truncation in each entry. In particular the products with \(\psi\) are meaningful.

We claim there are integrable variables \(Z,Z'\) such that
\begin{equation}
\fitmath{29}{(D_\epsilon^\pm\psi)_0\longrightarrow Z,\qquad
 ((D'_\epsilon)^\pm\psi)_0\longrightarrow Z'
 \quad\text{in }L^1(\mathbf P)}
\tag{Os8}
\end{equation}
with the same limits for both signs. Here \(\mathbf P\) denotes the joint limiting law. We give the Hilbert space justification since \(\psi\) need not be square summable.

On bounded stationary finite-range matrices \(C\) constructed covariantly from \(H\), take the seminorm
\[
\|C\|_A^2=\mathbf E(C A C^*)_{00}.
\]
The deterministic identity and \(v\) belong to this space. Quotient by null elements and complete, using polarization. Left multiplication by a lattice shift is unitary by stationarity of the marginal \((H,A)\), with adjoint the opposite shift. Left multiplication by the real diagonal \(V\) is self-adjoint of norm at most \(\lambda\), directly from the row formula. Consequently left multiplication by \(H\) defines a bounded self-adjoint operator \(\mathscr H\). A covariant matrix \(K\) constructed from \(H\) with \(\sum_l\sup_{\omega,x}|K_{x,x+l}|<\infty\) acts by bounded left multiplication, by writing each displacement as a diagonal multiplier times a shift. The displacement series converges in operator norm on this completion. Multiplication of two such series agrees with matrix multiplication by absolute summation. It follows that \(S_\epsilon^\pm\) acts as \(\epsilon(\epsilon I\pm i(\mathscr H-E))^{-1}\), since the inverse identities hold for those series. By the spectral theorem both signs applied to \(v\) converge in \(\|\cdot\|_A\) to the projection of \(v\) onto \(\ker(\mathscr H-E)\). The multipliers have modulus at most one and tend pointwise to \(1_{\{E\}}\).

From (Os7) and Cauchy--Schwarz,
\[
\mathbf E|(C\psi)_0|\le \|v\|\sqrt{\mathbf E A_{00}}\,\|C\|_A .
\]
This extends by continuity, agreeing with the exponentially decaying kernels by truncation. It proves the first assertion of (Os8). Repeat the same proof on the stationary marginal \((H',A')\), using the second bound in (Os7) with the integrable factor \(A_{00}\) from the joint law. No stationarity of \((H',\psi)\) is needed. This proves the second assertion.

There is also an exact trace identity at every fixed \(\epsilon\),
\begin{equation}
\begin{gathered}
\mathbf E(D_\epsilon^\pm\psi)_0
   =\mathbf E(S_\epsilon^\pm vJ)_{00}\\
=\mathbf E(vJ S_\epsilon^\pm)_{00}
   =\mathbf E(vJ)_{00}.
\end{gathered}
\tag{Os9}
\end{equation}
For the middle equality shift the summation index by stationarity of \((H,J)\). The absolute expectation sum converges by the exponential bound and the uniform first moments of \(J\). The last equality uses \(J(H-E)=0\), hence \(J S_\epsilon^\pm=J\) by multiplying the inverse identity on the right. This multiplication is legitimate entrywise by polynomial growth and exponential decay.

\subsection{Os5. Comparing the two signs after resampling}

Write \(g'_\epsilon=((H'-E-i\epsilon)^{-1})_{00}\) for the base-sample resolvent. Rank-one inversion, with the current unchanged, gives
\begin{equation}
\begin{gathered}
((D'_\epsilon)^+\psi)_0=(1-cg'_\epsilon)(D_\epsilon^+\psi)_0,\\
((D'_\epsilon)^-\psi)_0=(1-c\overline{g'_\epsilon})(D_\epsilon^-\psi)_0.
\end{gathered}
\tag{Os10}
\end{equation}
Indeed \(S_\epsilon^+=-i\epsilon(H-E-i\epsilon)^{-1}\). These identities extend from finite columns by the decay just proved. The variables \(g'_\epsilon\) are tight by Os2. Thus replacing either unprimed output on the right by \(Z\) costs \(o(1)\) in probability, by (Os8), first restricting to bounded multipliers and then removing that restriction. Subtraction and \(c\ne0\) almost surely give
\begin{equation}
|Z|\Im g'_\epsilon\longrightarrow0\quad\text{in probability}.
\tag{Os11}
\end{equation}

The last step must account for the two different limits. The kernel \(A'\) was obtained in law, whereas \(g'_\epsilon\) is evaluated on the base sample. Let \(\mathcal F\) be the sigma field of the base pair, \(h(t)=\min(1,\max(t,0))\), and let \(W\) be any bounded variable on the joint limiting space. Then
\begin{equation}
\lim_n\mathbf E[W h(\Im g'_{\eta_n})]
   =\mathbf E\!\left[\mathbf E(W\mid\mathcal F)\,h(A'_{00})\right].
\tag{Os12}
\end{equation}
Indeed \(g'_{\eta_n}\) is \(\mathcal F\)-measurable there. Replace \(W\) on the left by its conditional expectation. Approximate that function of the base pair in \(L^1\) by bounded continuous functions, using regularity of the fixed Borel probability on the compact countable product of potential intervals. The base law is independent of \(n\), and the multiplier is bounded by one. For each continuous approximation the convergence follows from the very joint weak convergence defining the marks in Os3. Removing the approximation proves (Os12).

Take \(W=1_{\{|Z|>d\}}\) for any \(d>0\). The left side vanishes by (Os11) and boundedness. Therefore \(\mathbf E(W\mid\mathcal F)\,h(A'_{00})=0\) almost surely. On \(\{\mathbf E(W\mid\mathcal F)=0\}\) the indicator \(W\) is zero almost surely. Thus \(W=0\) almost surely where \(A'_{00}>0\). Where \(A'_{00}=0\), (Os6) gives \(A_{00}=0\), so \(\psi=0\) by (Os7) and \(Z=0\) there by (Os8). Sending \(d\) to zero proves \(Z=0\) almost surely. Equations (Os8)--(Os9) and (Os5) now imply \(\eta_n B(E,\eta_n)\to0\).

The initial sequence was arbitrary and each such sequence has a subsequence with this conclusion. This proves the first pointwise limit in (Os1). The Poisson kernel at height \(r\) is at least \(1/(2r)\) on \(I_r(E)\), proving the second one. The argument used no boundary value at the chosen energy. At fixed disorder the same first limit holds for centers \(E_\eta\) with \(|E_\eta-E|\le C\eta\) by pointwise comparison of the two Poisson kernels, with a bounded factor depending on \(C\).
\section{Zero Projection of the Current onto the Kernel of the Liouvillian}\label{sec:p1-va}

\subsection{Va1. Statement}

Take the operator in Sec.~I at \textbf{any} fixed \(\lambda>0\). Work in infinite volume. Write \(X\) for one coordinate, \(v=i[H,X]\) and \(\tau(F)=\mathbb E\langle\delta_0,F\delta_0\rangle\). Inner products are linear in the second argument. Let \(\mathcal K_2\) be the completion of bounded covariant operators in the norm \(\tau(F^*F)^{1/2}\). Define
\[
\begin{gathered}
\mathcal L F=HF-FH,\qquad Q_0=1_{\{0\}}(\mathcal L),\\
V_t=\frac1t\int_0^t e^{isH}v e^{-isH}\,ds\quad(t\ne0).
\end{gathered}
\]
Left and right multiplication by \(H\) are commuting bounded self-adjoint operators on this space. The theorem is
\begin{equation}
Q_0v=0,\qquad \lim_{|t|\to\infty}\|V_t\|_{2,\tau}=0.
\tag{Va1}
\end{equation}
This answers the kernel question of Klein and M\"uller (KM)~\cite[Remark 6]{KM08} without any hypothesis on spectral type.

\paragraph{From one square estimate to all times.}
Put $\nu(I)=\Phi(I^2\cap\{a=b\})$. The first marginal bound in Os2 gives $\nu\ll da$. Since $\nu(I_r(E))\le\Phi(I_r(E)^2)=o(r)$ by (Os1), differentiation gives $\nu=0$. By the joint spectral theorem,
\begin{equation}
\Phi\{(a,b):a=b\}=\|Q_0v\|_{2,\tau}^2=0.
\tag{Va5}
\end{equation}
The multiplier of $V_t$ on the current vector is the average of $e^{is(a-b)}$ from $0$ to $t$. It is bounded by one and tends to zero off the diagonal. Dominated convergence proves (Va1), for both signs of time. This proves the projection statement with no separate analysis of the spectral types. Part I of the supplement gives the independent time-domain proof, including its extension to other dimensions.

In KM, (2.41) and (2.44) the measure denoted by \(\Psi\) is therefore zero. There is no Drude atom for any chemical potential at positive temperature. In Definition 2 of that paper the zero-temperature diagonal density is zero almost everywhere and admits the identically zero version. Just knowing (Va5) does not rule out concentration from nonzero frequencies in a thermal limit at an exceptional energy. That issue requires a separate estimate.

The averaged mean square displacement from one site obeys
\begin{equation}
\begin{gathered}
t^{-2}\mathbb E\sum_y y_j^2|\langle\delta_y,e^{-itH}\delta_0\rangle|^2\\
=\|V_t\|_{2,\tau}^2=o(1)
 \qquad (|t|\to\infty).
\end{gathered}
\tag{Va6}
\end{equation}
This follows by integrating the bounded commutator on the position domain: $tV_t=e^{itH}Xe^{-itH}-X$, with $X$ centered at zero. For any random state with finite expected squared norm, \(V_t\psi\to0\) in mean square. First take a finite support state with bounded random coefficients and use the column limits in mean square. Then use density and the deterministic norm bound. If \(\mathbb E\|X\psi\|^2<\infty\), its final position also has mean square \(o(t^2)\). No independence of the initial state is needed.

Both (Va6) and \(\Phi_\lambda\{|a-b|\le h\}=o(1)\) as \(h\downarrow0\) are uniform for \(\lambda\) in any compact subset of \((0,\infty)\). For a fixed continuous test of the difference the integral is continuous in \(\lambda\) by polynomial approximation and \(\|H_\lambda-H_{\lambda'}\|\le|\lambda-\lambda'|\) on the common field. Continuous cutoffs equal to one on \([-h,h]\), decreasing to \(1_{\{0\}}\), give uniform convergence by compactness and (Va5). For (Va6) bound the squared time multiplier by one on that interval and \(4/(th)^2\) on its complement. These uniform conclusions concern the energy integral. The clean case has \([H,v]=0\) and \(Q_0v=v\), so a uniform statement down to zero disorder would be incorrect.

\section{Canonical Zero-Temperature Limit of the Conductivity Measure}\label{sec:p1-th}

\subsection{Th1. Result}

Use Sec.~I, in infinite volume. The only disorder restriction is \(\lambda>0\). For one coordinate, let \(\Phi_\lambda(da,db)\) be the joint current measure in DC2, with \(w=a-b\). Let \(\Sigma^T_{\lambda,E}\) be the conductivity measure of KM at temperature \(T>0\) and chemical potential \(E\), in units with the Boltzmann constant equal to one. Write
\begin{equation}
\Gamma_{\lambda,E}(B)=\pi\int_{(a-E)(b-E)<0}
      \frac{1_B(w)}{|w|}\,d\Phi_\lambda(a,b).
\tag{Th1}
\end{equation}
The following conclusions hold on every compact disorder interval \(K\subset (0,\infty)\), uniformly in \textbf{all} real \(E\). Uniformity here does not presume a uniform lower bound on a local density of states.

\begin{enumerate}
\item The limit of \(\Sigma^T_{\lambda,E}\) as \(T\downarrow0\) is \(\Gamma_{\lambda,E}\) in total variation. This supplies a canonical \(\Sigma^0_{\lambda,E}\) at \textbf{every} level. For fixed disorder it is continuous in total variation in \(E\), with modulus uniform over \(K\). As a function of both parameters it is weakly continuous. It has no atom at zero.
\item Uniformly over these parameters, including sequences approaching any spectral boundary within this range,
\begin{equation}
\begin{gathered}
\lim_{r\downarrow0}\sup_{\lambda\in K,E}\Gamma_{\lambda,E}([-r,r])=0,\\
\lim_{r\downarrow0}\sup_{\lambda\in K,E}r^{-1}\Phi_\lambda([E-r,E+r]^2)=0,\\
\lim_{h\downarrow0}\sup_{\lambda\in K,E}h B_j(E,h)=0.
\end{gathered}
\tag{Th2}
\end{equation}
\end{enumerate}
Here \(B_j\) is the double Poisson integral of Os1 at the indicated disorder. In particular \(h A_E(h),h C_E(h)\to0\) uniformly for (DC1). No power estimate is implicit.
\begin{enumerate}
\item The zero-temperature optical sum is strictly positive at every energy strictly inside the spectrum. This asserts positive total mass and leaves open how much belongs to a shrinking neighborhood of zero. See Th4.
\item The position in the energy packets of Sp1, divided by the ballistic distance \(1/h\), converges to zero in the sense in Th5. This upper bound for unnormalized packets applies even without a boundary value assumption.
\end{enumerate}

The two relevant inputs are the diagonal statement (Va5) and the fixed-parameter result \(h B_j(E,h)\to0\) of the fixed-energy proof. Va5 alone would leave a possible exceptional set in the zero-temperature limit. Th2--Th3 below explain the upgrade from \textbf{individual} parameters to uniformity.

\subsection{Th2. Recovering the optical sum at a specified level}

Write \(\partial F=i[X,F]\), so \(\partial H=-v\). Both marginals of \(\Phi_\lambda\) are bounded by \(\|v\|^2\,da/(2\lambda)\) by one-site averaging. There is no mass on \(a=b\) by (Va5). For a smooth real function \(f\) decreasing from one to zero, put
\[
k_f(a,b)=\frac{f(b)-f(a)}{a-b},\qquad k_f(a,a)=-f'(a).
\]
The commutator and the trace rule give
\begin{equation}
\pi\int k_f\,d\Phi_\lambda=\pi\tau(v\partial f(H))
       =-\pi\tau((\partial v) f(H)).
\tag{Th3}
\end{equation}
For polynomials this follows by the product rule and \(\tau(\partial(v f(H)))=0\) from the vanishing diagonal. Approximate \(f'\) uniformly on a common spectral interval and integrate the approximating polynomials. Both the functions and their divided differences converge uniformly. This proves the outer equality and the commutator identity in the trace Hilbert space. The right side has absolute value at most \(\pi\|\partial v\|\le 2\pi\) when \(0\le f\le1\).

Fix \(\lambda,E\) and use a fixed smooth transition rescaled to \([E-t,E+t]\), equal to one below and zero above. Denote it by \(f_t\). Fatou gives \(\Gamma_{\lambda,E}(\mathbb R)\le2\pi\). The fixed-energy estimate implies
\begin{equation}
\Phi_\lambda([E-r,E+r]^2)\le 4r^2 B_j(E,r)=o(r)
\tag{Th4}
\end{equation}
since each Poisson factor there is at least \(1/(2r)\). For fixed \(M>2\), on \(|w|\le Mt\), \(k_{f_t}\) is at most \(C/t\), and nonzero only when both endpoints lie in the interval of radius \((M+1)t\) about \(E\). This part tends to zero by (Th4). The limiting sharp integrand has vanishing integral there by finiteness of (Th1). On \(|w|>Mt\) the two integrands agree unless at least one endpoint is in the transition interval. Their difference is at most \(2/(Mt)\), and the marginal bound gives an integrated error \(C_K/M\). First let \(t\downarrow0\), then let \(M\uparrow\infty\). Thus the exact optical sum at this specified energy is
\begin{equation}
S(\lambda,E)=\Gamma_{\lambda,E}(\mathbb R)
      =-\pi\tau\big((\partial v)1_{(-\infty,E)}(H_\lambda)\big).
\tag{Th5}
\end{equation}
There is no choice of a pointwise derivative of a measure in this identity.

\subsection{Th3. Uniformity and the thermal limit}

The right side of (Th5) is jointly continuous. Replacing the step by \(f_t\) gives a uniform \(O_K(t)\) error by the density bound and \(|\tau(CD)|\le\|C\|\tau(|D|)\) for self-adjoint \(D\). At fixed \(t\) use continuous functional calculus on the common disorder field. Also \(\Phi_\lambda\) varies weakly continuously by polynomial approximation of functions on the common spectral square, since \(\|H_{\lambda'}-H_\lambda\|\le|\lambda'-\lambda|\).

Choose a continuous increasing cutoff \(0\le q\le1\), zero on \([0,1]\), one on \([2,\infty)\). The integrals \(\int q(|w|/r)\,d\Gamma_{\lambda,E}\) are jointly continuous for each \(r>0\). The singularity at zero is absent and one can smooth the crossing indicators in energy with uniformly small errors by the marginal bound. They increase to \(S\) as \(r\downarrow0\). Dini's theorem on the compact disorder interval and a common compact interval containing the spectra proves uniform convergence. For exterior energies \(\Gamma\) is zero. Thus
\[
m_K(r)=\sup_{\lambda\in K,E}\Gamma_{\lambda,E}([-r,r])\longrightarrow0.
\]
For each \(\lambda\), changing \(E\) to \(E'\) costs at most \(2m_K(r)+C_K|E-E'|/r\) in total variation. Indeed above the cutoff frequency \(r\) a crossing can change only at an endpoint between the two levels. Here total variation means the norm of the signed difference. This proves the uniform continuity assertion in energy. Truncating in \(w\) proves joint weak continuity against any bounded continuous test.

At positive temperature (Va5) removes the diagonal part. Averaging (Th1) against \(p_T(E'-E)=(4T)^{-1}\operatorname{sech}^2((E'-E)/(2T))\) gives exactly \(\Sigma^T_{\lambda,E}\). This follows by integrating the kernel along the segment between the two endpoints, as in KM, Theorem 3(i). The uniform continuity just proved, the mass bound and the approximate identity property give uniform convergence in total variation. Equation (Th1) agrees with the sharp formula wherever the original commutator definition applies.

For \(I=[E-r,E+r]\) each off-diagonal pair in \(I^2\) crosses a set of levels in \(I\) of length \(|w|\). Using (Va5) and positivity,
\begin{equation}
\pi\Phi_\lambda(I^2)
 \le\int_I\Gamma_{\lambda,t}([-2r,2r])\,dt
 \le 2r m_K(2r).
\tag{Th6}
\end{equation}
This proves the uniform square estimate. Split the double Poisson integral at the square of radius \(h\), then into shells with maximal distance in \((2^j h,2^{j+1}h]\), \(j\ge0\). On such a shell one factor is at most \(2^{-2j}/h\), the other at most \(1/h\). Thus
\[
h B_j(E,h)\le C m_K(2h)+C\sum_{l\ge0}2^{-l}m_K(2^{l+2}h).
\]
Dominated convergence finishes (Th2). The bounds for \(C_E,A_E\) follow directly by (DC1), splitting \(h A_E(h)\) at any fixed frequency \(r>0\) and sending \(h\) then \(r\) to zero.

\subsection{Th4. Strict positivity of the total optical mass}

Suppose \(S(\lambda,E)=0\). Writing \(P=1_{(-\infty,E)}(H)\), positivity in (Th1) gives \(\|(1-P)vP\|_{2,\tau}=0\) by the joint spectral theorem, with the line at \(E\) null by the marginal bound. A covariant bounded operator with zero trace norm of its squared modulus has every column zero almost surely by translation. Taking adjoints gives \([P,v]=0\) almost surely.

Let \(e\) now denote the coordinate unit vector and put \(p(a,b)=P_{ab}\) for lattice sites. As the velocity is a nonzero imaginary multiple of a shift minus its inverse, commutation gives
\[
p(a+e,b)-p(a,b-e)=-\big(p(a,b+e)-p(a-e,b)\big).
\]
The left side thus equals minus its own value at \((a-e,b+e)\). Iterate. The expected squared norm of each entry on the iterated side tends to zero as its site separation tends to infinity, by stationarity and \(\sum_y\mathbb E|P_{y0}|^2\le1\). The left difference vanishes, so \(p(a+e,b+e)=p(a,b)\) for all sites almost surely. Covariance and ergodicity of the independent field under translation by this single unit vector imply that all entries are deterministic. Ergodicity here follows from independence of cylinder events after a sufficiently large translation and approximation by such events. Full covariance now gives a deterministic convolution operator. It commutes with the free hopping and with \(H\), hence with the random diagonal. Distinct site potentials are almost surely different, so all off-diagonal entries vanish. The projection would be zero or the identity. This is impossible strictly inside the almost sure spectral interval, where there are spectral points on both sides. Thus \(S(\lambda,E)>0\) there, with a positive minimum on compact subsets by continuity. The proof does not give a lower bound on the density of the optical measure at zero.

\subsection{Th5. Subballistic motion of filtered states}

For \(f\in L^2(\mathbb R)\) define \(u=h^{-1/2} f((H-E)/h)\delta_0\) and \(U_s=\exp(-is(H-E)/h)\). Uniformly over \(\lambda\in K,E\in\mathbb R\), for every \(\delta>0\), \(S_*<\infty\) positive and compact set \(\mathcal F\subset L^2(\mathbb R)\),
\begin{equation}
\lim_{h\downarrow0}\ \sup_{f\in\mathcal F}\mathbb E
       \sup_{|s|\le S_*}
       \|1_{\{|x|_\infty>\delta/h\}} U_s u\|^2=0 .
\tag{Th7}
\end{equation}
For \(g\in C_c^1([-M,M])\) extended as a continuously differentiable function, Ac3, (Ac9) gives
\[
\begin{gathered}
h^2\mathbb E\|X h^{-1/2}g((H-E)/h)\delta_0\|^2\\
=h\int\left|\frac{g((a-E)/h)-g((b-E)/h)}{a-b}\right|^2d\Phi_\lambda .
\end{gathered}
\]
Inside the square of radius \(2Mh\) this is bounded by \(\|g'\|_\infty^2\Phi_\lambda(I_{2Mh}^2)/h=o(1)\) by (Th2), writing \(I_s=[E-s,E+s]\). Outside, a nonzero numerator requires one point within \(Mh\), so the denominator has modulus at least half the larger distance. The dyadic bound of Th3 again tends to zero, with constants depending on \(M\) and \(\|g\|_\infty\). This proves a uniform second moment estimate for smooth profiles with common support and bounded \(C^1\) norms, including \(g(t)=e^{-ist}f(t)\) for smooth compactly supported \(f\).

For such \(f\), use the same estimate with \(-it e^{-ist}f(t)\) in the scalar profile variable \(t\) to control the derivative in \(s\). On a finite spatial truncation the supremum of the squared weighted norm is bounded by a constant times the integral over \([-S_*,S_*]\) of the squared norm and squared derivative by the one-dimensional Sobolev inequality. Let the truncation grow by monotone convergence. Thus the expected time supremum of the second moment multiplied by \(h^2\) tends to zero. Summing over directions gives (Th7) by Markov's inequality. The square root of the expression in (Th7) for one profile is a seminorm bounded by \((2\min K)^{-1/2}\|f\|_2\) by unitarity and averaging. Approximate a compact family by a finite net of smooth profiles to conclude.

Together with Sp1 and Sp6, for \(E\in\mathcal B_\lambda\) and a fixed nonzero \(f\), the packet has asymptotically all its mass between radii \(C h^{-1/3}\) and \(\delta/h\) for every fixed \(C,\delta>0\) throughout bounded scaled times. This statement holds for the sample-normalized state in mean as well. Indeed the unnormalized lost mass tends to zero in mean, the denominator converges in probability to a strictly positive random variable by (Sp1), and the lost fraction is at most one, with any bounded convention when the initial vector vanishes. The unresolved scale \(h^{-1/2}\) lies strictly between the two.

\section{Local Finite-Current Probes and Detection of the Absolutely Continuous Support}\label{app:p1-lc}

\subsection{Lc1. Statement and normalization}

Use the infinite lattice of Sec.~I and fix \(\lambda>0\). A finite real matrix \(C\) here has finite support in the lattice basis and satisfies \(C^{\mathsf T}=-C\). Set \(J=iC\), a Hermitian operator. For a nearest-neighbor field this describes a linear combination of oriented bond currents. Use the ordinary trace for this finite probe and write \(P_U=1_U(H)\). Define the positive finite symmetric measure
\[
\Phi_J(U\times W)=\mathbb E\operatorname{Tr}(P_U J P_W J).
\]
It is the joint spectral measure of commuting left and right multiplication by \(H\) on the Hilbert--Schmidt class at \(J\), averaged in disorder. The marginals have no fixed atoms by spectral averaging. Write \(G_\eta=(H-E-i\eta)^{-1}\), \(A_\eta=\Im G_\eta\). Let \(D=\lim_{\eta\downarrow0} A_\eta\) entrywise where it exists. Let \(\mathcal B_\lambda\) be the set defined in Sp1.

For Lebesgue-almost every \(E\), the following assertions hold simultaneously for all such \(C\). The measures below converge vaguely in two variables, with convergence on bounded continuity sets of Lebesgue measure,
\begin{equation}
\begin{gathered}
h^{-2}\Phi_J((E,E)+h\,\cdot\,)
 \ \longrightarrow\ c_J(E)\,du\,dv,\\
c_J(E)=\pi^{-2}\mathbb E\operatorname{Tr}(D J D J).
\end{gathered}
\tag{Lc1}
\end{equation}
Products with \(D\) under a trace only use its finite compression. In particular
\begin{equation}
\lim_{\eta\downarrow0}\mathbb E\operatorname{Tr}(A_\eta J A_\eta J)
 =\pi^2 c_J(E).
\tag{Lc2}
\end{equation}
On the a.c. part the null space is exactly the set of finite gradients,
\begin{equation}
\begin{gathered}
E\notin\mathcal B_\lambda \ \Longrightarrow\ c_J(E)=0,\\
E\in\mathcal B_\lambda \ \Longrightarrow\
 \big(c_J(E)=0\ \Longleftrightarrow\\
C=[H,\operatorname{diag}a]\text{ for real finitely supported }a\big).
\end{gathered}
\tag{Lc3}
\end{equation}
The commutator is independent of the random diagonal. Equivalently for nearest-neighbor fields, positivity on the a.c. part holds precisely when some finite loop has nonzero oriented sum. If all loop sums vanish, a path sum defines a scalar potential independent of the path, up to the sign of the hopping. It is constant outside a large cube by exterior connectivity, and we may subtract that constant. Any single bond has a nonzero plaquette sum.

Use the frequency difference \(w=u-v\) and the crossing set \(\mathcal C_E=\{(u-E)(v-E)<0\}\). The dissipative transition measure for the probe is
\[
\Xi_{J,E}(B)=\pi\int_{\mathcal C_E}1_B(w)\,|w|^{-1}\,\Phi_J(du,dv).
\]
It is finite at every \(E\). At the same almost-everywhere energies,
\begin{equation}
\begin{gathered}
\lim_{h\downarrow0}\frac{\Xi_{J,E}([-h,h])}{2h}\\
=\lim_{\eta\downarrow0}\frac1\pi\int
       \frac{\eta}{\eta^2+w^2}\,\Xi_{J,E}(dw)
 =\pi c_J(E).
\end{gathered}
\tag{Lc4}
\end{equation}
Only transitions across the Fermi level enter this definition. No extra static term is assigned to a local magnetic perturbation. The spatially uniform conductivity of DC1 is a separate observable. The order in (Lc1)--(Lc4) fixes the probe before the small-energy or frequency limit.

\section{Momentum-Space Current Matrix and the Two Transverse Channels}\label{app:p1-mo}

\subsection{Mo1. Main result}

Consider the actual homogeneous iid model of Sec.~I at fixed \(\lambda>0\). Work at \(E\in\mathcal B_\lambda\) of Sp1, so the boundary Green entries exist and the imaginary diagonal is positive almost surely. No neighborhood, rate of convergence, or perturbative assumption is needed. For \(b=(x,j)\) an edge from \(x\) to \(x+e_j\), set
\[
C_b=|\delta_x\rangle\langle\delta_{x+e_j}|-
       |\delta_{x+e_j}\rangle\langle\delta_x|,\qquad J_b=i C_b.
\]
For a real finite edge field \(u\) put \(C=\sum_b u_b C_b\), \(J=i C\), and
\[
\begin{gathered}
\mathcal E_\eta(u)=\mathbb E\operatorname{Tr}(A_\eta J A_\eta J),
 \qquad A_\eta\\
=\Im(H-E-i\eta)^{-1},\quad A_0=D=\lim_{\eta\downarrow0} A_\eta
\end{gathered}
\]
with entrywise interpretation at zero. Extend the real quadratic form to complex fields by adding the values on their real and imaginary parts. Define the circulation around the unit square in directions \(j,l\) by
\[
\mathcal C_{jl}u(x)=u_j(x)+u_l(x+e_j)-u_j(x+e_l)-u_l(x).
\]
There are deterministic \(\gamma>0\) and \(\eta_0>0\) depending on \(\lambda,E\) such that
\begin{equation}
\mathcal E_\eta(u)\ \ge\
 \gamma\sup_{x,j\ne l}|\mathcal C_{jl}u(x)|^2
 \quad(0\le\eta\le\eta_0)
\tag{Mo1}
\end{equation}
for \textbf{every} finitely supported field, with no bound on the number of sites or the magnitudes of the other currents. In particular, an arbitrary surrounding field cannot screen a fixed unit circulation down to zero in this norm.

Here is a bulk consequence. For \(\eta>0\) let \(K_\eta(k)\) be the three-by-three Hermitian matrix of the current correlations at wave vector \(k\) on the reciprocal torus, normalized so that
\begin{equation}
\begin{gathered}
\mathcal E_\eta(u)=\int \widehat u(k)^* K_\eta(k)\widehat u(k)\,dm(k),\\
\widehat u(k)=\sum_x e^{-ik\cdot x}u(x),\qquad dm=dk/(2\pi)^3 .
\end{gathered}
\tag{Mo2}
\end{equation}
Write \(d_j(k)=e^{ik_j}-1\), \(d=(d_1,d_2,d_3)^{\mathsf T}\). In the limit \(\eta\downarrow0\) the matrix measures \(K_\eta\,dm\) converge weakly to a positive matrix measure \(\mathcal K\). Write \(K_0\) for its density with respect to \(m\) in the Lebesgue decomposition, allowing an additional singular part. Then
\begin{equation}
\ker K_0(k)=\operatorname{span}\{d(k)\}
 \quad\text{for }m\text{-almost all } k.
\tag{Mo3}
\end{equation}
Thus both transverse polarizations are present almost everywhere in momentum space on the a.c. part. Conversely, at Lebesgue-almost every energy outside \(\mathcal B_\lambda\), \(K_\eta\to0\) in \(L^1(dm)\) by Lc5 and positivity. Appendix B gives a uniform inverse bound also at positive height.

\section{What determines the dc limit?}
The absence of a ballistic atom leaves open the rate at which the regular optical mass vanishes. For example, finiteness of the static norm $\sum_x x_j^2\mathbb E|P_{x0}|^2$ for the Fermi projection $P$ makes the inverse-frequency integral of the crossing measure finite by (Th1) and the divided-difference identity in Part II, Eq.~(DC5). This forces both dc readings to vanish. More precisely, for $h>0$,
\[
 \frac{\Gamma_{\lambda,E}([-h,h])}{2h}
 \le\frac12\int_{0<|w|\le h}\frac{d\Gamma_{\lambda,E}(w)}{|w|}.
\]
The adiabatic integrand is bounded by $1/(2\pi|w|)$ and tends to zero at nonzero $w$. This is the static criterion underlying the connection with localization~\cite{AG98,BES94}. Part II of the supplement gives the quantitative version: at an MT energy, a high-order propagation exponent $z_*>2$ suffices for vanishing dc response, and $z_*=3$ yields $h^{1/3+o(1)}$ for both readings. The exponent is an additional input.

\subsection{A constant field when the static norm diverges}

Nakano~\cite{Nakano02} proves that the two constant-field responses in his Eqs.~(1.3) and (1.5) vanish under his condition (1.6), finiteness of the static norm above. What are their values in the conducting interval, where this norm diverges? Aizenman and Graf~\cite[Appendix~A, Eqs.~(A.1)--(A.5) and (A.15)]{AG98} relate adiabatic linear response to a two-resolvent formula. Here we take the field limit directly in the constant-field experiment.

The checkerboard unitary reverses the hopping sign in Nakano's Eq.~(1.1) and commutes with position. Write $H=H_\lambda$, $X=X_1$, $P=P_E=1_{(-\infty,E]}(H)$, $v=i[H,X]$ and $\alpha_t^F(A)=e^{it(H+FX)}Ae^{-it(H+FX)}$. Let $J_F(t)=\tau(\alpha_t^F(v)P)$. Nakano's $\sigma_1$ averages $j(t)=\lim_{F\downarrow0}J_F(t)/F$ over $[0,T]$ before sending $T$ to infinity. His $\sigma_2$ first averages $J_F(t)/F$ with weight $\eta e^{-\eta t}$ on $[0,\infty)$, then sends $F\downarrow0$ and finally $\eta\downarrow0$.

For sufficiently small fixed $\lambda>0$, almost surely for every $E\in I_\lambda=(-r_-,r_-)$ of Ref.~\cite[Eq.~(O1)]{WenDC},
\begin{equation}
 -\sigma_1(\omega,E)=-\sigma_2(\omega,E)=\sigma(E)>0 .
 \tag{N1}
\end{equation}
Here $\sigma$ is the one-coordinate dc coefficient of Ref.~\cite[Eq.~(Pt1)]{WenDC}. For comparison, Gao~\cite[Theorem~1]{Gao} obtains a positive Lorentzian-regularized conductivity on a fixed interior interval. The minus signs convert velocity to charge current for the perturbation $+FX$. In this interval the static sum truncated at $|x|_\infty\le R$ grows as $(4\sigma(E)/\pi)\log R$ by Eq.~(Zp4) there.

\emph{Proof.} The trace per volume in Ref.~\cite[Eq.~(1.4)]{Nakano02} equals $\tau$ on one full event. Indeed, lattice translations add only a scalar to the field term. Apply the ergodic theorem at rational $F,t,E$, including the spectral projections at rational levels. The evolution of $v$ is norm continuous in $(F,t)$: in the interaction picture of $FX$ the hopping and velocity acquire continuous bond phases. To pass between rational levels, the normalized finite-box trace of $A(P_b-P_a)$ is bounded in modulus by $\|A\|$ times the square root of the normalized box trace of $P_b-P_a$ for $a<b$, by Cauchy--Schwarz. The integrated density of states is continuous by spectral averaging. These bounds extend the identity to all three parameters.

Since $J_0(t)=\tau(vP)=0$ by time reversal, the fixed-time Duhamel step of Nakano~\cite[Proposition~4.1 and Lemma~4.1]{Nakano02} gives, with $V_s=\alpha_s^0(v)$,
\begin{equation}
 \frac{J_F(t)}F=i\int_0^t\tau\big(\alpha_{t-s}^F([X,V_s])P\big)\,ds .
 \tag{N2}
\end{equation}
In fact $\|[X,V_s]\|\le\|[X,v]\|+2s\|v\|^2$ for $s\ge0$, by commuting $X$ through both propagators. Thus (N2) is bounded by $C(t+t^2)$ independently of $F$. Strong convergence of the propagators as $F\to0$ (or the bond-phase representation) and stationarity of $P$ give $j(t)=i\int_0^t\tau([X,V_s]P)\,ds$.

Move the commutator only after replacing $P$ by the Fermi function $f(H)$ at temperature $\theta>0$ and level $E$. This converges to $P$ in $\mathcal K_2$ as $\theta\downarrow0$ by the density bound (cf.~\cite[Proposition~2.8, Step~3]{Nakano02}). At positive temperature the holomorphic functional calculus gives the bounded commutator by the divided difference $f^{[1]}(a,b)=(f(a)-f(b))/(a-b)$, with derivative on the diagonal. Since $[X,H]=iv$,
\[
\begin{aligned}
 i\tau([X,V_s]f(H))&=-i\tau(V_s[X,f(H)])\\
 &=\int \cos(sw) f^{[1]}(a,b)\,d\Phi_\lambda\\
 &=-\pi^{-1}\!\int\cos(sw)\,d\Sigma^\theta_{\lambda,E}(w).
\end{aligned}
\]
The first identity uses the zero trace of a position commutator, the second symmetry under $a\leftrightarrow b$, and the last Sec.~IV (Th3). Its total-variation limit at fixed $t$ yields
\begin{equation}
 -j(t)=\frac1\pi\int\frac{\sin(tw)}{w}\,d\Gamma_{\lambda,E}(w).
 \tag{N3}
\end{equation}
Averaging over $[0,T]$ replaces $\sin(tw)/w$ by $(1-\cos(Tw))/(Tw^2)$. For fixed $\eta>0$ the polynomial majorant after (N2) permits the field limit inside the exponential average; its kernel is $\eta/(\eta^2+w^2)$. Both kernels are understood by continuity at zero.

By Ref.~\cite[Pt5 and the proof of (Pt11)]{WenDC}, $\Gamma_{\lambda,E}([-r,r])/(2r)\to\sigma(E)$. Evenness gives vague convergence of $T\Gamma_{\lambda,E}(d u/T)$ to $\sigma(E)\,du$. For either rescaled kernel, taking $T=1/\eta$ in the second, the tail $|u|>L$ costs $O_E(1/L)$ by dyadic summation of the linear mass bound. Both $(1-\cos u)/(\pi u^2)$ and $1/(\pi(1+u^2))$ integrate to one. This proves (N1) without differentiating the sharp projection.\hfill$\square$

\begin{acknowledgments}
I thank Fumihiko Nakano for suggesting the question of dc conductivity when the static Fermi-projection norm diverges and for drawing my attention to the work of Aizenman and Graf~\cite{AG98}.

We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25890107/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25890107}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}

\appendix
\section{Finite-probe classification and the sharp Fermi step}
\subsection{Lc2. Two-site averaging with the coupling retained}

Fix distinct sites \(x,y\), let \(A_\eta[x,y]\) denote the principal two-by-two block and write
\[
\begin{gathered}
G_\eta[x,y]=(\operatorname{diag}(s,t)-Z_\eta)^{-1},\\
Z_\eta=\begin{pmatrix}a&b\\b&d\end{pmatrix},\\
Y=\Im Z_\eta=\begin{pmatrix}A&B\\B&D_1\end{pmatrix}>0.
\end{gathered}
\]
Here \(s,t\) are the two independent site values. The remaining data depend only on the exterior. In the notation of Os2, with \(r=s-\Re a\), \(\beta=\Re b\), \(z_s=d+b^2/(s-a)\),
\[
\begin{gathered}
\det A_\eta[x,y]=\frac{\det Y}{|s-a|^2|t-z_s|^2},\\
\fitmath{0}{|s-a|^2\Im z_s
 =D_1(r+\beta B/D_1)^2+(\det Y)(A+\beta^2/D_1).}
\end{gathered}
\]
Integration first in \(t\), then in \(s\), over the entire real line gives
\begin{equation}
\begin{gathered}
\int_{\mathbb R^2}\det A_\eta[x,y]\,ds\,dt
 =\pi^2\sqrt{\frac{\det Y}{A D_1+\beta^2}}\\
=\pi^2\sqrt{\frac{\det Y}{\det Y+|b|^2}}.
\end{gathered}
\tag{Lc5}
\end{equation}
Indeed the first integral leaves \(\pi\det Y/(|s-a|^2\Im z_s)\), and the quadratic denominator has the displayed completed square. Thus the conditional mean is bounded by the right side times \((2\lambda)^{-2}\). The factor depending on \(b\) will eliminate a possible singular concentration. The bound by \(\pi^2/(2\lambda)^2\) alone does not give this.

Work at an energy where the scalar limit exists almost surely, as is the case for almost every energy by Sp2. Then all entries converge simultaneously. In the real case the limiting two-site compression is invertible, with real inverse and nonzero off-diagonal entry by Ra2. Hence \(Y\to0\) and \(b\) has a nonzero limit for almost all exteriors. Equation (Lc5) and dominated convergence give
\begin{equation}
\mathbb E\det A_\eta[x,y]\longrightarrow0 .
\tag{Lc6}
\end{equation}
This includes the possible singular continuous case.

In the a.c. case \(D_{xx}>0\) at every site almost surely by Sp2. For every pair,
\begin{equation}
\det D[x,y]>0\quad\text{almost surely}.
\tag{Lc7}
\end{equation}
Indeed resample a single independent site \(k\) by an increment \(c\). With \(G\) the limiting complex Green matrix and \(P_k\) the one-site projection,
\begin{equation}
\begin{gathered}
G'=U G,\qquad D'=U D U^*,\\
U=I-qG P_k,\quad q=c/(1+cG_{kk}).
\end{gathered}
\tag{Lc8}
\end{equation}
These are finite-coordinate identities, obtained at positive height first. The determinant after the change is rational in the real increment with no real pole since \(\Im G_{kk}>0\). For almost every exterior, start from one value at which the identities hold for almost every new value by Fubini. Vanishing of the determinant occurs either almost everywhere or almost nowhere in that variable. Thus its indicator is invariant under resampling any single site. This implies it is constant almost surely by independence, approximation by finite cylinders and invariance under each finite set of replacements. If it vanished for one displacement almost surely, the unit vectors in a Gram representation of \(D\) would be collinear almost surely at all consecutive multiples of the displacement. Their inner products in absolute value would then all be one. But \(G_{0j}\to0\) in probability at infinity by Sp8, and \(D_{00}^{-1},D_{jj}^{-1}\) are tight by positivity and stationarity. This contradicts collinearity and proves (Lc7).

The imaginary part of the limiting two-site Green matrix is now positive definite, so that matrix is invertible. Also the limiting \(Y\) is positive definite by \(\Im(-M^{-1})=(M^{-1})^*(\Im M)M^{-1}\) for an invertible matrix \(M\). At each such exterior the two-site imaginary parts converge uniformly for \((s,t)\in[-\lambda,\lambda]^2\), by the positive lower eigenvalue of this limiting \(Y\). The bound in (Lc5) allows passage through the exterior mean. In either spectral case we have proved
\begin{equation}
\det A_\eta[x,y]\longrightarrow\det D[x,y]\quad\text{in }L^1.
\tag{Lc9}
\end{equation}
Here nonnegativity, almost sure convergence and convergence of means give the last assertion by dominated convergence of the minimum with the limit. There is no uniform integrability claim for a product of two uncorrected diagonal entries.

\subsection{Lc3. Classification of all currents of finite support}

For a real Gram factorization \(D=F F^{\mathsf T}\), write \(F_i\) for row \(i\). Such a countable collection is obtained by completing the formal real span with this Gram matrix after division by the null space. All products below involve finitely many rows in each entry. In the a.c. case suppose \(c_J(E)=0\). The squared Hilbert--Schmidt norm of \(F^{\mathsf T} C F\) is \(\operatorname{Tr}(D J D J)\), so
\[
F^{\mathsf T} C F=0
 \quad\text{almost surely}.
\]
This holds also after each independent replacement. In (Lc8) a complex factor of \(D'\) is \(F'=UF\). On every finite set of rows the complex range of this factor equals the range of the corresponding compression of \(D'\), and is invariant under conjugation since \(D'\) is real. Thus the vanishing of \((F')^*C F'\) also gives \((F')^{\mathsf T} C F'=0\) as a complex bilinear form. These observations allow the same vectors to be used on both sides of the replacement.

Put \(Z=G C F\). Expanding the last bilinear equality under replacement at \(k\), the linear term in \(q\) gives
\[
F_k^{\mathsf T} Z_k-Z_k^{\mathsf T}F_k=0 .
\]
The quadratic term vanishes because \(G C G\) is skew symmetric under transpose. The coefficient identity holds for almost every original sample, since \(q\ne0\) for almost every replacement and all identities hold jointly by Fubini. As \(F_k\ne0\), there are complex numbers \(\alpha_k\) with \(Z_k=\alpha_k F_k\) for every \(k\). These numbers are independent of the choice of factor, since \(\alpha_k=(G C D)_{kk}/D_{kk}\). The factor relation is valid also for the complex factor at the new sample. Indeed the squared length of the row difference for a given coefficient is determined by its Gram matrix.

Now \(G'=UG\), \(F'=UF\) give
\[
\begin{gathered}
Z'_i=\alpha_i F_i-q\bigl(G_{ik}\alpha_k+(G C G)_{ik}\bigr)F_k\\
=\alpha'_i(F_i-qG_{ik}F_k).
\end{gathered}
\]
In this calculation the additional \(q^2\) term is zero by \((G C G)_{kk}=0\). For \(i\ne k\) the two rows are independent by (Lc7), so \(\alpha'_i=\alpha_i\) and
\begin{equation}
(G C G)_{ik}=(\alpha_i-\alpha_k) G_{ik}.
\tag{Lc10}
\end{equation}
Both sides vanish also for \(i=k\). Multiply by \(T=H-E\) on the left and right. Since \(TG=GT=I\) entrywise and \(T\) has finite rows and columns, this gives
\[
C=T\operatorname{diag}\alpha-\operatorname{diag}\alpha\,T.
\]
No domain assertion for the infinite matrix \(\operatorname{diag}\alpha\) is required. Taking real parts and subtracting the common constant outside a cube containing the support gives the finitely supported \(a\) in (Lc3). Existence for one sample suffices, since only deterministic edge differences occur. Conversely \(TD=DT=0\) entrywise by the Green equation and finite boundary values, so a finite diagonal commutator gives \(D C D=0\). This proves (Lc3). The null case off the a.c. set follows from \(D=0\).

\subsection{Lc4. Sharp windows and sharp Fermi steps}

For \(J\) supported on a single unordered pair with unit amplitude,
\(\operatorname{Tr}(A_\eta J A_\eta J)=2\det A_\eta[x,y]\) by direct multiplication. For a finite sum of such probes the trace is the squared Hilbert--Schmidt norm of \(A_\eta^{1/2}J A_\eta^{1/2}\). Cauchy--Schwarz bounds it by a fixed finite linear combination of these determinants. Equation (Lc9) gives uniform integrability along every sequence of heights decreasing to zero. Entrywise convergence then proves (Lc2).

For almost every deterministic \(E\), almost surely the matrix measures on all finite sets divided by \(h\) in the rescaled coordinate \((u-E)/h\) converge vaguely to \(D\,du/\pi\). Indeed scalar spectral differentiation at \(E\) gives the two one-sided limits for intervals with an endpoint at zero in rescaled coordinates. Take differences, polarize in pairs and use the bound on the total variation of each off-diagonal measure in a compact interval by the geometric mean of the two diagonal masses. This proves the assertion first on rational intervals, then for continuous tests by step approximation. The order of quantifiers follows from Fubini and countability. The same argument on rectangles gives the samplewise product-measure limit for \(\operatorname{Tr}(P_U J P_W J)\). To pass through expectation on \([-K,K]^2\) in rescaled coordinates, the rescaled total mass is bounded by
\[
(1+K^2)^2\operatorname{Tr}(A_h J A_h J)
\]
since \(1_{[E-Kh,E+Kh]}(H)\le(1+K^2)h A_h\) and the sample product measure is positive. The preceding uniform integrability proves (Lc1). The choice of good energies uses only all basis pairs and the scalar boundary limits. Thus the assertions concern all finite probes at the same good energies. For every deterministic center and \(r>0\), including exceptional energies, the same majorant and (Lc5) imply
\begin{equation}
\Phi_J([E-r,E+r]^2)\le C_{\lambda,J}r^2 .
\tag{Lc11}
\end{equation}

On the crossing set and \(0<|w|\le r\) both energies are within \(r\) of \(E\). Divide into dyadic shells of upper radii \(2^{-k}r\) and apply (Lc11) on each. This gives \(\Xi_{J,E}([-r,r])\le C'_{\lambda,J}r\), proving finiteness using bounded spectral support. In the sharp average discard \(|w|\le\delta h\) at cost \(O(\delta)\). Then (Lc1) applies to the bounded rescaled integrand away from the diagonal, since the discontinuities have zero planar measure. In the rescaled crossing triangle of either sign and at fixed absolute difference \(s\in(0,1]\), the allowed first coordinate has length \(s\). Integrating \(1/s\) thus gives one per sign. Taking \(\delta\downarrow0\) yields the first limit in (Lc4). For the other limit let \(F(r)=\Xi_{J,E}([-r,r])\). Integrating by parts gives
\[
\frac1\pi\int_0^\infty \frac{2t}{(1+t^2)^2}\frac{F(\eta t)}{\eta}\,dt .
\]
The bound \(F(\eta t)/\eta\le C'_{\lambda,J}t\) permits dominated convergence. Use \(F(\eta t)/\eta\to 2\pi c_J(E)t\) and \(\int_0^\infty t^2(1+t^2)^{-2}dt=\pi/4\). This proves (Lc4).

\subsection{Lc5. Which spatial limits survive}

Let \(S_\lambda\) be the closed support of the expected a.c. spectral measure at the origin. For every finite non-gradient probe,
\[
\operatorname{supp}(c_J(E)\,dE)=S_\lambda
\]
by (Lc3) and Sp2. This identity also controls all open sets, because a nonnegative measurable density has zero integral on an open set precisely when it vanishes there almost everywhere. In particular it gives the entire spectral support even when pointwise densities are undefined at individual boundary points.

There is a bulk consequence for currents with oscillating spatial phases. Write \(J_x\) for the translate by \(x\) of a unit bond current in a fixed coordinate direction. For \(\eta>0\) let
\[
\begin{gathered}
K_\eta(x)=\mathbb E\operatorname{Tr}(A_\eta J_0 A_\eta J_x),\\
\widehat K_\eta(k)=\sum_x K_\eta(x)e^{ik\cdot x},
 \quad k\in[-\pi,\pi]^3 .
\end{gathered}
\]
The sum is absolutely convergent at each \(\eta\), by the exponential resolvent bound D3, (R5). The kernel is positive definite by the squared norm argument of Lc4 and stationarity. Thus \(\widehat K_\eta\ge0\), as also follows by testing a plane wave on growing cubes and dividing by volume. With normalized Haar measure \(dk/(2\pi)^3\), for almost every \(E\) off \(\mathcal B_\lambda\),
\begin{equation}
\|\widehat K_\eta\|_{L^1}=K_\eta(0)\longrightarrow0 .
\tag{Lc12}
\end{equation}
The physical homogeneous current integral of Os1 equals \(\widehat K_\eta(0)\), with orientation chosen so that \(v=\sum_x J_x\). To see this, expand \(\tau(A_\eta v A_\eta v)\), translate one bond to zero in every summand, and sum the translated root over all lattice sites to form the ordinary trace. Absolute summability follows from the same resolvent estimate at fixed height.

The two occurrences of zero in this calculation have different meanings. The left side of (Lc12) integrates over all wave numbers, whereas the spatially uniform field samples just zero wave number. Convergence of nonnegative functions in \(L^1\) need not imply convergence there. Moreover vanishing of a dc response alone would still allow unbounded higher displacement moments. Thus the spectral boundary identified here is not yet identified with the boundary of SI.
\section{Stability and transverse rank}
\subsection{Mo2. Stability of the rank-one argument}

By translations and the finitely many directions, a failure of (Mo1) would give a fixed unit square and real fields \(u^{(n)}\) with unit circulation around it and \(\mathcal E_{\eta_n}(u^{(n)})\to0\), for a sequence \(\eta_n\to0\) allowing zero terms. A complex-valued countersequence would give a real one by separating its parts. Suppress \(n\) on matrices and set \(G=(H-E-i\eta_n)^{-1}\), using the entrywise boundary value when necessary. Write \(A_{\eta_n}=F F^{\mathsf T}\) with real rows and use \(Z=G C F\), as in Lc3. A factor can be chosen measurably by successive orthogonalization on an enumeration of the sites, setting the new coordinate to zero if its squared residual norm vanishes. All finite rows lie in a common separable Hilbert space. The norm of \(F^{\mathsf T}C F\) in the Hilbert--Schmidt class tends to zero in probability by the expectation hypothesis.

Replace a fixed site \(k\) independently. The common factor \(F'=UF\) in (Lc8) can be complex. For any such factor of the real Gram matrix of the new sample, the squared Hilbert--Schmidt norm of \((F')^{\mathsf T} C F'\) equals \(\operatorname{Tr}(A'_{\eta_n} J A'_{\eta_n} J)\). This follows by expanding the square and using \(F'(F')^*=A'_{\eta_n}=\overline{A'_{\eta_n}}\) on the finite support. Thus the new bilinear form also tends to zero in probability. Subtraction as in Lc3 gives
\[
\|F_k^{\mathsf T}Z_k-Z_k^{\mathsf T}F_k\|_{\rm HS}
 \longrightarrow0\quad\text{in probability}.
\]
Indeed \(q^{-1}=1/c+G_{kk}\) is tight since \(c\) is an atomless difference and the diagonal converges. The variables \(q,G_{ik}\) are tight as well by (Lc8) and the positive imaginary limit.

Define \(\alpha_i=(G C A_{\eta_n})_{ii}/(A_{\eta_n})_{ii}\). Subtraction of the orthogonal projection onto \(F_i\) gives
\begin{equation}
Z_i=\alpha_i F_i+o_{\mathbb P}(1)
\tag{Mo4}
\end{equation}
for each fixed \(i\), in the row norm. Indeed the squared norm of the alternating form at \(i\) is \(2\|F_i\|^2\|Z_i-\alpha_iF_i\|^2\), and \(\|F_i\|^{-1}\) is tight. Equation (Mo4) holds for the primed sample with the chosen complex factor, since the norm of this error depends only on the Gram matrix and the Green entries of that sample. There is no bound presumed for \(\alpha_i\) or \(C\).

Fix \(i\ne k\). Expand \(G' C F'\) \textbf{before} any approximation and use \((G C G)_{kk}=0\) to get exactly
\[
Z'_i=Z_i-qG_{ik}Z_k-q(G C G)_{ik}F_k.
\]
Using (Mo4) at just those rows gives
\[
(\alpha_i-\alpha'_i)F_i+
 q\big((\alpha'_i-\alpha_k)G_{ik}-(G C G)_{ik}\big)F_k
 =o_{\mathbb P}(1).
\]
The smallest eigenvalue of their two-row Gram matrix has tight reciprocal by (Lc7) and almost sure convergence. Both coefficients thus tend to zero in probability. Multiplying only errors by tight variables, we obtain
\[
(G C G)_{ik}-(\alpha_i-\alpha_k)G_{ik}=o_{\mathbb P}(1).
\]
The diagonal difference is identically zero. Multiplication by \(H-E-i\eta_n\) on both sides uses only a fixed finite number of entries at each specified pair, with bounded coefficients. Consequently
\[
C_{ij}-[H,\operatorname{diag}\alpha]_{ij}=o_{\mathbb P}(1)
\]
on each edge of the chosen square. Its commutator circulation vanishes exactly. This contradicts unit circulation and proves (Mo1). In particular no growing coefficient multiplying a small residual has been dropped.

\subsection{Mo3. The two transverse polarizations}

For \(\eta>0\), the entries of \(K_\eta\) are obtained by summing \(\mathbb E\operatorname{Tr}(A_\eta J_{0,j} A_\eta J_{x,l})e^{ik\cdot x}\) over \(x\). The absolute convergence and positivity arguments of Lc5 apply to all polarizations. Each Fourier coefficient converges as \(\eta\downarrow0\) by (Lc2) and real polarization. The total masses of the traces are bounded by the single-bond estimate (Lc5). Positivity bounds the total variation of each entry by the trace mass. Uniform approximation by trigonometric polynomials therefore gives a unique weak limit \(\mathcal K\) on the compact torus, representing \(\mathcal E_0\).

Let \(\mathcal M\) denote any one of \(K_\eta\,dm\) for \(0<\eta\le\eta_0\) or \(\mathcal K\). Set \(\xi=\operatorname{Tr}\mathcal M\), \(W=d\mathcal M/d\xi\), a positive semidefinite matrix almost everywhere. For \(j<l\) let \(b_{jl}\) be the column whose adjoint sends \(z\) to \(d_j z_l-d_l z_j\). With \(q=\widehat u\), (Mo1) at the origin gives
\[
\left|\int b_{jl}^*q\,dm\right|^2
 \le \gamma^{-1}\int\|W^{1/2}q\|^2\,d\xi .
\]
This defines a bounded linear functional on the subspace of \(L^2(\xi;\mathbb C^3)\) consisting of \(W^{1/2}q\) for trigonometric polynomials \(q\). Extend by continuity to its closure. Hilbert space representation gives \(g\) with \(\int\|g\|^2d\xi\le\gamma^{-1}\) and \(b_{jl}\,dm=W^{1/2}g\,d\xi\) as vector measures, by testing all trigonometric polynomials. On the absolutely continuous part write \(d\xi=r\,dm\) and \(K=rW\). Then \(b_{jl}=K^{1/2}(\sqrt r\,g)\) almost everywhere. In particular \(b_{jl}\) belongs to the range of \(K\) and
\[
\int b_{jl}^* K^+ b_{jl}\,dm\le\gamma^{-1},
\]
where the superscript \(+\) denotes the Moore--Penrose inverse. This follows by taking the least-norm preimage under \(K^{1/2}\). Since
\(\sum_{j<l} b_{jl} b_{jl}^*=|d|^2 I-dd^*\),
the range contains \(d^\perp\) almost everywhere and
\begin{equation}
\int |d|^2\operatorname{Tr}(\Pi_{d^\perp}K^+)\,dm\le3/\gamma .
\tag{Mo5}
\end{equation}
The value at \(k=0\) has zero Haar measure. At zero height, a finitely supported scalar potential has zero form on its gradient by (Lc3). In particular take the gradient of a point mass, whose transform is \(d\). Thus \(\int d^*\,d\mathcal K\,d=0\), meaning the integral of the quadratic form on this vector field. Positivity gives \(K_0 d=0\) almost everywhere and proves (Mo3).

For example, on the region \(|d|\ge\delta>0\) the Haar measure of wave numbers admitting a unit transverse vector \(v\) with \(v^*K v\le s\) is at most \(3s/(\gamma\delta^2)\). Indeed, since \(v\) is in the range, \(1\le(v^*K v)(v^*K^+v)\), and the second factor is at most the trace in (Mo5). This is uniform as height decreases. Conversely outside the a.c. set the Haar measure where even the largest eigenvalue exceeds any fixed \(s>0\) goes to zero, at the good energies in Lc1.

\subsection{Mo4. Relation to homogeneous transport}

There is a direct identity for the remaining polarization. For positive height,
\begin{equation}
\fitmath{29}{d(k)^* K_\eta(k)d(k)
   =\eta^2\sum_x |1-e^{ik\cdot x}|^2\,\mathbb E|G_\eta(0,x)|^2 .}
\tag{Mo6}
\end{equation}
To see it, for a real scalar \(f\) of finite support the gradient current is \(-i[H,f]\) in the negative hopping convention. In the spectral representation the squared form is the double integral of
\((u-v)^2 p_\eta(u)p_\eta(v)\) against the joint measure of the multiplier \(f\), with \(p_\eta(u)=\eta/((u-E)^2+\eta^2)\). The integrand is exactly \(\eta^2|(u-E-i\eta)^{-1}-(v-E-i\eta)^{-1}|^2\). Taking the Hilbert--Schmidt norm of the resolvent commutator gives \(\eta^2\sum_{x,y}|f(x)-f(y)|^2\mathbb E |G_\eta(x,y)|^2\). Split complex \(f\) into real and imaginary parts. Fourier inversion and testing all trigonometric polynomials give (Mo6) by continuity at positive height. In particular
\[
\begin{gathered}
\lim_{q\to0}\frac{d(qe_j)^* K_\eta(qe_j)d(qe_j)}{q^2}\\
=\eta^2\sum_x x_j^2\mathbb E|G_\eta(0,x)|^2=B_j(E,\eta).
\end{gathered}
\]
At fixed height dominated convergence is justified by exponential decay. At fixed \(k\), (Mo6) is at most \(4\eta\,\mathbb E(A_\eta)_{00}\le2\pi\eta/\lambda\) by Ward and spectral averaging. Thus testing only the zero-height longitudinal form discards exactly the curvature entering transport. The transverse estimate (Mo5) does not bound this curvature. In particular the order of limits is decisive even for a.c. energies. Neither the equality of boundaries requested in the main question nor a claim of positive uniform dc conductivity follows from (Mo3).

\subsection{Mo5. No residual atom at any wave vector}

The weak limit has no point mass, including at \(k=0\). In fact at the a.c. energies of Mo1, its Fourier coefficients
\[
\mathbb E\operatorname{Tr}(D J_{0,j}D J_{x,l})
\]
tend to zero as \(|x|\to\infty\). Each product in the trace contains two matrix elements of \(D\) between the two bond supports, both tending to zero in probability by Sp8. By Hilbert--Schmidt Cauchy--Schwarz on the union of the two bonds the absolute value of the sample trace is bounded by
\[
2\sqrt{\det D[0,e_j]\det D[x,x+e_l]} .
\]
The first determinant is integrable by (Lc9), and the family of second determinants is uniformly integrable by stationarity. The arithmetic mean bound for the geometric mean gives uniform integrability of the sample traces, proving the decay. For the positive trace measure, average its Fourier coefficients over \([-L,L]^3\cap\mathbb Z^3\) with a conjugating phase at any selected wave vector. The average tends to zero by decay. By dominated convergence in the Fourier integral it also tends to the mass at that vector, since the normalized sums of phases are bounded by one and converge to zero elsewhere. Positivity gives the matrix assertion. In particular for every \(\eta_n\downarrow0\) and \(r_n\downarrow0\),
\[
\sup_a \int_{|k-a|\le r_n}\operatorname{Tr}K_{\eta_n}(k)\,dm(k)\longrightarrow0
\]
with periodic distance. Otherwise take a convergent subsequence of centers and use the upper bound for weak convergence on closed balls of any fixed positive radius about the limiting center. Shrinking that radius would force an atom. The conclusion concerns integrated weight, with no division by volume of the ball. It therefore still allows a nonzero limiting value at its center.

\end{document}